\documentclass[11pt,reqno]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,mathtools,amssymb}
\usepackage[a4paper,textwidth=151mm,textheight=229mm,centering,headheight=14pt,headsep=16pt]{geometry}
\usepackage{xcolor}
\definecolor{linkink}{RGB}{28,65,94}
\usepackage[colorlinks=true,linkcolor=linkink,citecolor=linkink,urlcolor=linkink]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Int}{\operatorname{int}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\im}{\operatorname{im}}
\title[CW structures on four-manifolds]{CW structures on topological four-manifolds}
\author[Renxun Huang]{\NoCaseChange{Contributed by Renxun Huang}}
\date{}
\hypersetup{pdftitle={CW structures on topological four-manifolds},
  pdfauthor={Renxun Huang},pdfcreator={},pdfproducer={},bookmarksnumbered=true,
  bookmarksopen=true,bookmarksopenlevel=1,pdfdisplaydoctitle=true}
\begin{document}

\begin{abstract}
We prove that a closed connected oriented topological four-manifold
homeomorphic to a CW complex is homotopy equivalent to a closed smooth
four-manifold. In particular, Freedman's $E_8$ manifold admits no CW
structure. Starting from the continuous attaching maps, we recover a mapping
cylinder neighborhood of the two-skeleton and
show that the nonflat points in each open two-cell form a locally
finite set. After extracting one two-handle from each two-cell, the
remaining piece retracts onto the one-skeleton. The key point is that
its boundary inclusion induces an isomorphism on fundamental groups,
even when nonflat points accumulate on the one-skeleton.
\end{abstract}

\maketitle

\section{Introduction}

Every closed connected topological $n$-manifold is homotopy equivalent
to a finite $n$-dimensional CW complex. For $n\ne4$ one can choose the
complex to be homeomorphic to the manifold
\cite[Theorems~3.13 and~3.16]{FNOP2025}. Does every topological
four-manifold admit a CW structure? This is Problem~4.119 in the
$K3$ list \cite{K3}. The compact case also appears as
Question~3.15 in \cite{FNOP2025}.

A CW structure here is a homeomorphism to an ordinary CW complex.
Each characteristic map takes the interior of a ball homeomorphically
onto a cell, but its restriction to the boundary can identify points
arbitrarily in the preceding skeleton. Thus the failure of the $E_8$ manifold
to admit a triangulation leaves open the possibility of a CW
structure \cite[\S2]{Manolescu}. We rule out that possibility by
giving a necessary condition on the homotopy type of a manifold
with a CW structure.

\begin{theorem}\label{thm:main}
Let $M$ be a closed connected oriented topological four-manifold.
If $M$ admits a CW structure, there is an orientation-preserving
homotopy equivalence $M\to X$ to a closed smooth four-manifold $X$.
\end{theorem}

\begin{corollary}\label{cor:eight}
Freedman's closed simply connected topological four-manifold with
intersection form $E_8$ admits no CW structure.
\end{corollary}

\begin{proof}
Choose the orientation for which the intersection form is positive
definite \cite{Freedman1982}. If the manifold admitted a CW structure,
Theorem~\ref{thm:main} would give a closed smooth simply connected $X$
with the same form. Since $H^3(X;\Z)\cong H_1(X;\Z)=0$, every class
in $H^2(X;\Z/2)$ lifts integrally. Evenness of the form and the Wu
formula give $w_2(X)=0$. Rokhlin's theorem
\cite[Theorem~8.8]{FNOP2025} would then give $16\mid\sigma(X)$,
whereas $\sigma(X)=8$.
\end{proof}

\subsection{The boundary of a neighborhood of the one-skeleton}
Fix a CW structure on $M$ and write $G=M^{(1)}$ and $L=M^{(2)}$.
The complex is finite by compactness \cite[Proposition~A.1]{Hatcher}.
It has dimension four by invariance of dimension applied to a cell
of maximal dimension. The graph $G$ is connected since cells of
dimension at least two cannot join distinct components.
Write $c_i$ for the number of $i$-cells and $H_r$ for the orientable
four-dimensional one-handlebody of genus $r$. Thus $H_0=D^4$ and
$\partial H_r\cong\#^r(S^1\times S^2)$, with the empty connected sum
understood to be $S^3$.

The following decomposition isolates the part of $M$ we will replace.

\begin{proposition}\label{prop:decomp}
There is a decomposition $M=W\cup_Z V$ along a connected bicollared
three-manifold $Z=\partial W=\partial V$ with the following properties.
\begin{enumerate}
\item[(i)] $W$ is smoothable and is obtained from $H_{c_3-c_4+1}$ by
attaching one two-handle for each two-cell.
\item[(ii)] $V$ deformation retracts onto $G\subset\Int V$.
\item[(iii)] The inclusion $i:Z\hookrightarrow V$ induces an
isomorphism on fundamental groups.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:main} from Proposition~\ref{prop:decomp}]
Let $h=b_1(G)$. By (ii) and (iii), $\pi_1 Z$ is free of rank $h$.
Prime decomposition, the sphere theorem and the three-dimensional
Poincar\'e theorem give $Z\cong\#^h(S^1\times S^2)$. Indeed, a prime
orientable summand other than $S^1\times S^2$ with infinite
fundamental group would be aspherical. Its group would be free as
a subgroup of $\pi_1Z$, contrary to the nonzero third homology of
the summand. A finite subgroup of a free group is trivial.

Give $W$ the smoothing in (i) and choose a diffeomorphism
$b:Z\to\partial H_h$, orienting $H_h$ so that the gluing to $W$
preserves the given orientation. The inclusion
$j:\partial H_h\to H_h$ induces an isomorphism on fundamental groups.
Both $V$ and $H_h$ have the homotopy type of a graph, so the
isomorphism $j_*b_*i_*^{-1}$ is realized by a homotopy equivalence
$k:V\to H_h$. Since $H_h$ is aspherical, $ki$ is homotopic to $jb$.
Using the collar of $Z$ in $V$, we may arrange $ki=jb$. We obtain
\[
  \id_W\cup k\colon M=W\cup_Z V\longrightarrow X=W\cup_b H_h .
\]
The boundary inclusions are cofibrations. Both adjunctions are
therefore homotopy pushouts, so the map is a homotopy equivalence.
It has degree one since it is the identity over a ball in $\Int W$.
\end{proof}

\subsection{Recovering the handles}
To construct $W$ we start with the four-cells and work down to
the two-skeleton. In Section~\ref{sec:cylinder} we pair the two
sides of each open three-cell to obtain a presentation
\[
 M=L\cup_p H_g,\qquad p:Y=\partial H_g\longrightarrow L,\qquad
 g=c_3-c_4+1 .
\]
An inward collar of $Y$ gives a mapping cylinder neighborhood of $L$.
For instance, in the standard CW structure on $\mathbb{CP}^2$,
$p$ is the Hopf fibration $S^3\to\mathbb{CP}^1$. The cylinder over
a closed disk is a two-handle attached along a solid torus. Its framing
is $+1$ since neighboring Hopf fibers link once~\cite{AkbulutKirby}.

In general the preimage of a small open disk in a two-cell has
the homology of a circle, but its fundamental group can be noncyclic.
Compression in $Y$ shows that the nonflat points form a locally
finite set in each open two-cell (Section~\ref{sec:defects}).
We identify the three-manifolds over the regular regions and find
knot exteriors about the exceptional fibers in
Section~\ref{sec:sources}. In Section~\ref{pl:section} we straighten
the projection over a regular disk by reparametrizing the cylinder
levels, with control up to the attaching circle.

Removing one such disk from each two-cell leaves a space that
retracts onto $G$. To establish (iii) we must still control the
accumulation of nonflat points along $G$. In Section~\ref{gr:section}
we use the attaching maps along the edges to prove that
$\pi_1(V\setminus G)\to\pi_1 V$ is an isomorphism. In
Section~\ref{sec:boundary} we identify $\pi_1 Z$ and
$\pi_1(V\setminus G)$ as quotients of the same link group by the
same normal meridians.

Throughout, homology and cohomology have integral coefficients unless
specified otherwise. We suppress basepoint paths when only conjugacy
classes of subgroups or normal closures are involved.

\subsection*{AI disclosure}
This document was fully generated by GPT-6 Astra.
I claim no credit for the results. I decided to make the document public because
it may be of interest to others, and because not everyone has access to the same
models. Anyone interested in working through the details and writing an
exposition is welcome to do so.

\section{A mapping cylinder for the two-skeleton}\label{sec:cylinder}

For a map $p:Y\to L$, write $C_p$ for the quotient of
$(Y\times[0,1])\sqcup L$ obtained by identifying $(y,0)$ with $p(y)$.
We first recover such a neighborhood of $L$ in $M$. Each skeleton
$M^{(j)}$ has covering dimension at most $j$ by the countable closed
sum theorem, applied to compact subsets exhausting the open cells.
In particular the four-cells are dense, and $M\setminus L$ is
connected by Alexander duality.

\begin{theorem}\label{thm:cylinder}
There is a continuous surjection $p:Y=\partial H_g\to L$, where
$g=c_3-c_4+1$, and a homeomorphism
\[
                   L\cup_p H_g\longrightarrow M
\]
restricting to the identity on $L$. In particular, $L$ has a
neighborhood $C_p$ with exterior a copy of $H_g$, and
$Y\cong\#^g(S^1\times S^2)$.
\end{theorem}

\begin{proof}
\emph{The two sides of a three-cell.}
Let $K=M^{(3)}$ and let $f:\coprod_v S^3_v\to K$ be the disjoint
union of the top attaching maps. The union of the closed characteristic
images is compact and contains the dense union of the four-cells, so
$f$ is onto. Removing a smaller concentric open ball in each top
characteristic disk leaves $C_f$, by the finite adjunction description
of the CW topology. An open three-cell $e$ is open in $K$. The restriction
$f^{-1}(e)\to e$ is proper, and $f^{-1}(e)$ is an open three-manifold.
Its mapping cylinder with the free end removed is open in $M$. The
Lacher--Wright local flatness
theorem in dimensions $(4,3)$ therefore applies to $e$
\cite[Theorem~9.2]{LacherSurvey}.

The two local sides can be labeled continuously along $e\cong\R^3$.
For $u\in f^{-1}(e)$ assign the label of the side occupied by its
inward radial segment close to $f(u)$. A sufficiently short segment
and nearby directions stay in a flat chart and on the same side,
by continuity and connectedness. This partitions $f^{-1}(e)$ into
clopen subsets $U_+,U_-$, regardless of whether the same four-cell
occurs on both sides of $e$. Each restriction $f:U_\pm\to e$ is
proper and onto. For surjectivity take a sequence on the chosen side
tending to the given base point. Compactness gives a limiting source
direction, which must have the chosen label.

The cylinder of each side map has a half-space neighborhood at each
point of its base. To see this in a flat chart about $x\in e$, cover the
compact direction fiber at $x$ by finitely many source patches whose
short radial segments remain in the chart, with their respective side
labels. Shrinking about $x$ and using properness puts all directions
over the smaller patch in this cover. The common truncated cylinder
is a neighborhood of $x$. Take a smaller flat ball inside it. Away
from the base every point has a unique radial coordinate, so the
intersection of the side cylinder with this ball is the corresponding
half-ball. This half-ball is contractible and remains so after removal of
its flat face. Thus the
cylinder is locally contractible in all degrees modulo its base in
Lacher's sense. The source and target of each proper side map are
Euclidean neighborhood retracts, so the map is cell-like by
\cite[Corollary~2.4]{LacherII}. Its fibers are connected, and it is
a proper surjection onto a connected space, so its domain is connected
and lies in a single $S^3_v$.

\emph{Straightening the two boundary maps.}
Fix a characteristic map $\chi_e:D^3\to K$ and identify $e$ with
$\R^3$, using the radial compactification
$\rho_3(z)=z/(1+|z|)\in\Int D^3$ followed by $\chi_e$. On either
side write $f_e:U\to\R^3$ for $f$ in this coordinate. The open set
$U\subset S^3_v$ is prime in the sense of
\cite[Theorem~A(c)]{Siebenmann}. A punctured closed summand in $U$
would be a compact region in $S^3_v$ bounded by a bicollared
two-sphere, hence a ball by Schoenflies. Siebenmann's theorem gives
homeomorphisms $b,b_j:U\to\R^3$ at uniform Euclidean distances at
most $1$ and $1/j$, respectively, from $f_e$. Set $\beta=\rho_3 b:U\to\Int D^3$ and write
\[
 q=\rho_3 f_e\beta^{-1},\qquad q_j=\rho_3 b_j\beta^{-1}.
\]
The maps $f_e b^{-1}$ and $b_jb^{-1}$ have bounded displacement in
$\R^3$, so $q$ and $q_j$ extend by the identity on $\partial D^3$.
The extended homeomorphisms $q_j$ converge uniformly to $q$ by
uniform continuity of $\rho_3$.

We need the change in the boundary map to extend over the open
four-cell. In the compactified coordinates approximate each
$q_j$ uniformly within $1/j$ by a homeomorphism $h_j$ compactly
supported in $\Int D^3$. To do so replace a boundary-fixing map $a$
by $z\mapsto s a(z/s)$ on $|z|\le s$ and by the identity outside,
with $s<1$ close to one. The same formula, with $s$ ranging from
zero to one, gives an isotopy of $h_{j+1}h_j^{-1}$ with displacement
at most $\|h_{j+1}-h_j\|_\infty$. Composing it with $h_j$ and
concatenating the isotopies, starting with an isotopy from the
identity to $h_1$, gives a path $a_t$, $0\le t<1$, of
homeomorphisms converging uniformly to $q$. On each compact
time interval the supports lie in a compact subset of the open ball.
On $U$ set $\lambda_t=\beta^{-1}a_t^{-1}\beta$ and extend by the
identity. The finitely many side patches are disjoint, so these
maps together define homeomorphisms $\lambda_t$ of the top
characteristic spheres. On each patch
\[
              \|qa_t^{-1}-\id\|_\infty=\|q-a_t\|_\infty .
\]
After composing with the uniformly continuous $\chi_e$, this gives a
uniform limit of $f\lambda_t$, equal to $\chi_e\beta$ on $U$. For each old
top characteristic map
$\Phi$, the formula $ru\mapsto\Phi(r\lambda_r(u))$ on $r<1$ extends
to this boundary limit by uniform continuity of $\Phi$. It is still
a homeomorphism from the open four-ball onto its original cell.

\emph{Gluing the four-balls.}
Each side is now parametrized by $\Int D^3$ with the same map
$\chi_e$. Fix $0<\rho<1$. On each side expand the compact coordinate
ball of radius $\rho$ onto $D^3$, sending the remaining radii to
one. Explicitly, $k(r)=\min(r/\rho,1)$ is the uniform limit of radial
homeomorphisms which are the identity near $1$. For $t<1$ set
$R_t=\rho+(1-\rho)t$, $a_t=(1+R_t)/2$, and interpolate linearly
between the values $0,R_t,a_t,1$ at $0,\rho,a_t,1$. The preceding
radial extension on the top cells applies again. On the compact ball
the new map is $z\mapsto\chi_e(z/\rho)$, and for $r\ge\rho$ the new
value at $ru$ is $\chi_e(u)\in L$.

Glue the paired compact three-balls by their common coordinates.
They are locally flat and disjoint, including their rims. This gluing
of the top characteristic four-balls gives a four-manifold $H$ with
one zero-handle per four-cell and one one-handle per three-cell.
The characteristic maps descend and map $\Int H$ bijectively onto
$M\setminus L$ and $\partial H$ into $L$. The first restriction is
a homeomorphism by invariance of domain. The image of $H$ is closed
and contains the dense complement of $L$, so its boundary maps
onto $L$. Connectedness and the orientation of $M\setminus L$
make $H$ the orientable one-handlebody of genus $c_3-c_4+1$.
The induced map from the compact adjunction to $M$ is a continuous
bijection. An inward boundary collar of $H$ gives the stated $C_p$.
\end{proof}

\subsection{Inverse images in the boundary}
For $O\subset L$ set $S(O)=p^{-1}(O)$ and write $F_x=p^{-1}(x)$.
We call an open two-cell a \emph{page}. A point of a page is
\emph{regular} if the pair consisting of $M$ and the page is locally
homeomorphic there to $(\R^4,\R^2)$.
For $O$ open in $L$ the cylinder over $O$, truncated to heights
$[0,\epsilon)$, will be denoted by $C(O,\epsilon)$. Such cylinders
form a neighborhood basis at a target point when $O$ shrinks to the
point and $\epsilon$ tends to zero. Indeed, the fiber is compact,
and properness of $p$ puts the full inverse image of a smaller
target neighborhood into any prescribed neighborhood of the fiber.

\begin{lemma}\label{lem:duality}
The fibers of $p$ are connected. If $O\subset L$ is nonempty, open
and contractible, then there are natural isomorphisms
\begin{equation}\label{eq:source-duality}
 H_c^{4-j}(O)\cong \widetilde H_{j-1}(S(O))\qquad(j\ge1).
\end{equation}
For an open coordinate disk $D$ whose closure is a disk in a page,
$S(D)$ is an irreducible open three-manifold with the homology of a
circle. An orientation of the page determines a generator of
$H_1(S(D))$ compatible with inclusion of nested disks.
\end{lemma}

\begin{proof}
A separation of a fiber would give disjoint open source sets
containing its two parts. By properness they contain the entire
inverse image of a small target neighborhood. A four-ball about the
target point inside its truncated cylinder meets positive-height
rays from both sets, so deleting $L$ disconnects that ball. This
contradicts local Alexander duality, since the relatively closed set
$L$ in a four-ball has covering dimension at most two. Thus $p$ is
monotone.

Let $C_O$ be the cylinder over $O$ with the full height interval
$[0,1]$. It is an oriented four-manifold with boundary $S(O)$.
The retraction $C_O\to O$ is proper, as is the homotopy obtained by
shrinking the height. We use compactly supported \v Cech cohomology
on open subsets of $L$. Poincar\'e--Lefschetz duality and the exact
sequence of the pair give
\[
 H_c^{4-j}(O)\cong H_c^{4-j}(C_O)
 \cong H_j(C_O,S(O))\xrightarrow{\ \partial\ }
 \widetilde H_{j-1}(S(O)),
\]
where the last map is an isomorphism since $C_O$ is contractible.
For inclusions of such open sets, extension by zero on the left
corresponds to inclusion on the right. In the disk case the
compactly supported orientation class therefore gives compatible
generators. On a small regular disk this generator is the normal
circle. Indeed the inclusion of $S(D)$ into $C_D\setminus D$ is a
homotopy equivalence, and the relative class in
$H_2(C_D,C_D\setminus D)$ is represented by a transverse disk at an
interior point of $D$.

The complement $L\setminus D$ is connected. In the characteristic
disk the annular remainder meets its outer rim, and every other
cell attaches to the connected one-skeleton. Hence
$Y\setminus S(D)$ is connected by proper monotonicity. Any locally
flat two-sphere in $S(D)$ represents zero in $H_2(Y)$ and separates
$Y$. One of its closed sides lies in $S(D)$. Its cap is a
connected-sum factor of $Y$, hence a connected sum of copies of
$S^1\times S^2$ by prime decomposition and three-dimensional
Poincar\'e recognition. A positive-rank factor contributes a
nonzero class to $H_2(Y)$ through its punctured side, which is
impossible since $H_2(S(D))=0$. Thus this side is a ball and $S(D)$ is irreducible.
\end{proof}

\begin{lemma}\label{lem:flat}
Let $O$ be an open subset of a two-cell. The embedding of $O$ is
locally flat if and only if the following condition holds at every
$x\in O$. For every sufficiently small disk $x\in D\subset O$ there
is a disk $x\in D'\subset D$ for which the image of
$\pi_1 S(D')\to\pi_1 S(D)$ is cyclic.
\end{lemma}

\begin{proof}
The truncated cylinders form a neighborhood basis at $x$. Deleting
the base leaves a product of the disk source with an open interval,
naturally for smaller disks and heights. If the cyclic-image condition holds
at each point, every prescribed neighborhood contains a smaller
one whose complement group has abelian image in the larger
complement group. This is the local $1$-alg condition. The surface
$O$ is closed in the open four-manifold $C(O,\epsilon)$, so
the four-dimensional corollary of Venema's local flatness criterion
applies to that pair \cite[Theorem~1.3 and its corollary]{Venema1997}.
Conversely, at a locally flat point a product chart between two
truncated cylinders factors the complementary group map through the
infinite cyclic fundamental group of the deleted chart. Its image is
cyclic and maps onto $\Z$ in homology by Lemma~\ref{lem:duality}.
\end{proof}

\section{Local finiteness of the nonflat set}\label{sec:defects}

Fix a page $e$. All disks in this section are open coordinate disks
with closed disk contained in $e$. For a fixed outer disk $D_0$ put
\[
 W(D_0)=\left\{x\in D_0\ \middle|\
 \begin{array}{l}
 \im\bigl(\pi_1 S(D)\to\pi_1 S(D_0)\bigr)\text{ is noncyclic}\\
 \text{for every disk } D\text{ with } x\in D\subset D_0
 \end{array}\right\}.
\]
Write $B=\bigcup_{D_0}W(D_0)$. If a point belongs to $W(D_0)$,
it belongs to $W(D_1)$ for every smaller disk $D_1$ about that
point, by composition. Thus $B$ consists of the points where the
cyclic-image condition fails. The issue is that a noncyclic image
detected in a small disk might become cyclic on passage to a
larger disk. We first bound $W(D_0)$ for fixed $D_0$ by compression.
We then surround each point of $B$ by tori which remain
incompressible in the inverse image of any prescribed outer disk.

\begin{theorem}\label{thm:defects}
The nonflat set of $e$ is $B$ and is locally finite in $e$. For
every disk $D_0$ we have $B\cap D_0=W(D_0)$.
\end{theorem}

\subsection{Compression in a compact three-manifold}
Let $\mathcal S$ be the class of free products of finitely many closed
orientable surface groups and a finitely generated free group. Every subgroup
of a group in $\mathcal S$ with cyclic abelianization is cyclic. Indeed the
Kurosh subgroup theorem gives a free product of a free group and subgroups of
surface groups. A connected cover of an orientable closed surface of positive
genus is either a noncompact surface, with free fundamental group, or a
closed surface of positive genus, with first Betti number at least two.
Abelianizing the free product proves the assertion, including for subgroups
of infinite rank. It follows that a homomorphism to a group in $\mathcal S$
has cyclic image if its domain has cyclic abelianization, and trivial image
if its domain is perfect.

\begin{lemma}\label{lem:packing}
Let $P$ be an irreducible orientable open three-manifold with $H_2(P)=0$, and
let $Q\subset P$ be a compact connected irreducible three-dimensional
submanifold with nonempty boundary. There is a bound depending only on $Q$ on
the number of pairwise disjoint compact connected three-dimensional
submanifolds $K_i\subset\Int Q$ such that $\pi_1 K_i\to\pi_1P$ does not
factor through a group in $\mathcal S$. All boundaries here are locally flat.
\end{lemma}

\begin{proof}
Take any finite family of $k$ such submanifolds and cut $Q$ along their
boundary components. Mark the $k$ resulting regions $K_i$. Each cutting
surface separates $Q$, since a closed oriented surface in $P$ intersecting a
loop algebraically once would have nonzero class in $H_2(P)$. Work in a
compatible PL structure, or round the finitely many collars before
compression.

Suppose that a nonspherical cutting surface admits a compressing disk in an
adjacent region $U$. Transfer a thin regular neighborhood of the disk from
$U$ to the region on the other side. These regions are distinct by
separation. A mark on the enlarged region persists, since the old inclusion
factors through the enlarged one. Cutting $U$ along the disk expresses its
fundamental group as the free product of the groups of the new components,
with one free generator added in the nonseparating case. If the maps of all
these groups into $\pi_1P$ factored through groups in $\mathcal S$, then the
old map for $U$ would do so as well. For the additional generator use the
original image of that generator in $\pi_1P$. A mark on $U$ therefore passes
to one of its descendants, and the $k$ marks remain on distinct regions.
Every new interface is again a closed orientable surface in $P$ and separates
by the same homology argument.

An interface sphere bounds a ball in $Q$. Regions on the ball side map
trivially to $\pi_1P$. Delete the sphere and the interfaces on that side, and
join the ball to the outer region.

For the nonspherical surfaces $F$, each disk compression strictly decreases
$\sum_F(2\,\mathrm{genus}(F)-1)$. Deleting spheres introduces no new
interfaces. The process ends with every remaining surface incompressible from
both incident regions. The loop theorem and the normal form for the resulting
graph of groups give $\pi_1$-injectivity of these surfaces in $Q$.

We may assume $k\ge2$. The dual graph is a tree since each surface separates.
Retain $k-1$ edges whose removal leaves $k$ subtrees, each with one mark. The
surfaces for these edges are pairwise nonparallel and none is
boundary-parallel. In fact, a product between parallel surfaces, or a product
collar to $\partial Q$, would contain a whole complementary region of the
retained surfaces and hence a marked region of the full decomposition. Its
group map would factor through the group of the surface bounding the product.
Kneser--Haken finiteness for closed incompressible surfaces in the fixed $Q$
bounds $k-1$ independently of their genera \cite[Theorem~III.20]{Jaco}.
\end{proof}

For later use, a compact subset of a connected irreducible open
three-manifold $P$ is contained in the interior of a compact connected
irreducible submanifold. Choose a compact connected manifold neighborhood and
adjoin the closures of the relatively compact complementary components. There
are only finitely many complementary components because the boundary is a
compact surface. A ball in $P$ bounded by a sphere in the interior of the
enlargement misses every non-relatively-compact complementary component, so
lies in the enlargement.

\begin{lemma}\label{lem:witness}
$W(D_0)$ is locally finite in $D_0$. Consequently $B$ is countable in $e$.
\end{lemma}
\begin{proof}
For $D_*\Subset D_0$, take $P=S(D_0)$ and choose a fixed compact irreducible
$Q\subset P$ with $p^{-1}(\overline D_*)\subset\Int Q$, using
Lemma~\ref{lem:duality} and the preceding construction. For any finite family
of distinct $x_i\in W(D_0)\cap D_*$ take disjoint small disks $D_i\Subset
D_*$ about these points. Choose compact connected manifold neighborhoods
$K_i\subset S(D_i)$ of $F_{x_i}$. Properness supplies a smaller disk $D_i'$
with $S(D_i')\subset\Int K_i$. If $\pi_1K_i\to\pi_1P$ factored through a
group in $\mathcal S$, then the image from $\pi_1 S(D_i')$ would be cyclic,
since $H_1 S(D_i')=\Z$. This contradicts the choice of $x_i$.
Lemma~\ref{lem:packing} bounds the number of points in every such finite
family.

 By the observation preceding Theorem~\ref{thm:defects}, the union of the $W(D_0)$ over a countable disk basis is $B$. Each $W(D_0)$ is countable by a compact exhaustion of $D_0$.
\end{proof}

\subsection{A separating torus over a circle}
Even when a circle in the page misses the countable set $B$, no annulus about
it has yet been shown locally flat. The next argument uses the cyclic-image
condition only at points on the circle.

\begin{lemma}\label{lem:rimtorus}
Let $C$ be a Jordan curve in a coordinate disk $D_0$ with $C\cap
B=\varnothing$. Let $A\Subset D_0$ be an open annular collar of $C$ with two
Jordan boundary curves. There is a locally flat embedded torus $T\subset
S(A)$ bounding a compact side in $S(D_0)$. This side contains the inverse
image of the inner complementary disk and misses the inverse image of the
outer complementary region.
\end{lemma}
\begin{proof}
Put $P=S(D_0)$. Let $\ell:\pi_1P\to\Z$ be the winding determined
by the oriented disk marking in Lemma~\ref{lem:duality}. Cover $C$
by disks $U\subset A$ for which $\pi_1S(U)\to\pi_1S(A)$ has cyclic
image. Such a disk exists at each point of $C$ by applying the
cyclic-image criterion inside a disk in $A$. Subdivide an oriented
traversal of $C$ into arcs from $z_i$ to $z_{i+1}$ in successive
disks $U_i$, with indices taken cyclically. Choose $y_i\in F_{z_i}$
and a disk $V_i\subset U_{i-1}\cap U_i$ about $z_i$. The disk marking
gives a based loop $m_i$ in $S(V_i)$ with $\ell(m_i)=1$.
Choose a path $w_i$ in $S(U_i)$ from $y_i$ to $y_{i+1}$.
In $\pi_1(S(A),y_i)$, both $m_i$ and $w_i m_{i+1}w_i^{-1}$ belong
to the cyclic image from $S(U_i)$. On this image $\ell$ is an
isomorphism onto $\Z$, since it takes $m_i$ to $1$. Thus
$w_i m_{i+1}w_i^{-1}=m_i$. Multiplication around the circle shows
that $w=w_1\cdots w_k$ commutes with $m_1$. Mapping the two
generators to $m_1,w$ therefore extends over the two-cell of $T^2$
to a map $f:T^2\to S(A)$.

Represent $\ell$ by a circle-valued map on $P$. Pair its restriction
to $S(A)$ with the angular map of $A$ composed with $p$, using the
angle that increases along $C$. Under this map $S(A)\to T^2$, the
windings of $m_1$ are $(1,0)$ since $p(m_1)$ lies in a disk. Each
$p(w_i)$ is homotopic relative to its endpoints to its arc of $C$
in $U_i$. Thus the composite $T^2\to S(A)\to T^2$ has matrix
$\bigl(\begin{smallmatrix}1&\ell(w)\\0&1\end{smallmatrix}\bigr)$
on $\pi_1$. In particular $f$ is $\pi_1$-injective and its
fundamental class has nonzero image in $H_2(S(A))$.

To see that $S(A)$ is irreducible, take a locally flat sphere in it
and a ball that it bounds in $P$, supplied by Lemma~\ref{lem:duality}.
The inverse images of the two components of $D_0\setminus A$ are
connected by properness and monotonicity. Each misses the sphere and
must lie entirely on one side. The outer preimage is non-relatively
compact in $P$. The inner one contains the source of a disk whose
$H_1$ maps onto $H_1(P)$. Neither can lie in the ball, so the ball
lies in $S(A)$.

Enclose $f(T^2)$ in the interior of a compact connected irreducible
$N\subset S(A)$ by the construction after Lemma~\ref{lem:packing}.
The composite winding calculation still gives $\pi_1$-injectivity
for $f:T^2\to N$, and $\ell|_N$ is nonzero. Represent its dual in
$H_2(N,\partial N)$ by a properly embedded oriented surface.
Compression preserves this relative class and terminates after
discarding spheres. Spheres bound balls and boundary-parallel
components have zero relative class. At least one incompressible component,
possibly a properly embedded
disk, has nonzero relative class. In particular it is two-sided and
not boundary-parallel, which verifies the Haken hypothesis. Shalen's
absolute enclosing theorem now homotopes $f$ in $N$ into a compact
Seifert submanifold $Q\subset\Int N$ with torus boundary
\cite[Proposition~3.9]{Shalen}. Take the component carrying $f$.

The map $H_2(Q)\to H_2(Q,\partial Q)$ factors, under excision in a collar, as
\[
 H_2(Q)\longrightarrow H_2(P)\longrightarrow
 H_2(P,P\setminus\Int Q)\cong H_2(Q,\partial Q).
\]
It is zero since $H_2(P)=0$. Exactness gives a surjection
$H_2(\partial Q)\to H_2(Q)$. As $f_*[T^2]$ passes through $Q$,
some boundary torus $T$ has nonzero class in $H_2(S(A))$.
In $P$ a finite three-chain bounds $T$. Its local multiplicity
is constant on each component of $P\setminus T$, vanishes off its
compact support, and changes by one across the oriented torus.
The two sides are therefore distinct, and the closure of the side
of nonzero multiplicity is compact. The connected outer preimage
lies on the noncompact side. If the inner preimage lay there as
well, the compact side would be contained in $S(A)$ and its
fundamental chain would bound $T$ there. This contradicts the
choice of $T$ and proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:defects}]
Fix $x\in B\cap D_0$ and use concentric coordinate circles about $x$. By
countability, we may choose a sequence of radii decreasing to zero whose
circles miss $B$. Use Lemma~\ref{lem:rimtorus} on disjoint thin collars to
obtain nested compact sides $K_n$, with torus boundaries, forming a
neighborhood basis of $F_x$ in $P=S(D_0)$. Indeed each side contains a
smaller disk source and is contained in a slightly larger one, and $p$ is
proper. Each $K_n$ is irreducible since its connected exterior in $P$ is
non-relatively-compact. Its first homology surjects onto $H_1(P)$ since it
contains a whole smaller disk source.

If arbitrarily deep $K_n$ were solid tori, then in every prescribed disk
about $x$ one could place such a torus containing a still smaller disk
source. The image from that source would factor through $\Z$, giving the
cyclic-image criterion at $x$. Thus all sufficiently deep $K_n$ are not solid
tori. Their boundary tori are incompressible in $P$. An interior compression
of a torus boundary in a compact irreducible manifold with that single
boundary component makes it a solid torus. An exterior compression would
enlarge $K_n$ by a two-handle to a compact region with spherical boundary.
The ball bounded by this sphere in the open irreducible $P$ is the compact
region itself. This would kill the image of $H_1(K_n)$ in $P$. The loop
theorem on each side and van Kampen now give $\pi_1$-injectivity of $\partial
K_n$ in $P$.

Any $S(D)$ for $x\in D\subset D_0$ contains such a $K_n$. Its image in
$\pi_1P$ therefore contains a copy of $\Z^2$. This proves $B\cap D_0\subset
W(D_0)$, and the reverse inclusion holds by definition.
Lemma~\ref{lem:witness} implies that $B$ is closed and locally finite in the
open cell. Its complement is open and satisfies the criterion of
Lemma~\ref{lem:flat} at every point, so is locally flat there. Conversely, a
flat chart about a point of $B$ would factor a sufficiently small
complementary group map through $\Z$, contradicting its defining property.
\end{proof}

\section{Normal circles and knot exteriors}\label{sec:sources}

We now identify the three-manifolds $S(O)$ over the regular parts of
a page. The normal circle determines a preferred class in their
fundamental groups. We will use it both to recognize the meridian
of a knot exterior at a nonflat point and to construct two-handles
at regular points.

\begin{lemma}\label{lem:models}
Over a locally flat open disk the source is an open solid torus.
Over a locally flat open annular band in a page disk the source
is $T^2\times\R$, with ends corresponding to the two base ends.
This includes a punctured disk and allows nonflat points in the
omitted inner region.
Over a twice-punctured locally flat disk the source is the product of
$S^1$ and the interior of a compact pair of pants. In each case the
circle in the normal plane is the marked fiber class.
\end{lemma}

\begin{proof}
In the open cylinder on a locally flat disk or annulus, the base
is a closed, properly embedded surface. Its oriented normal bundle
exists by the topological normal-bundle theorem
\cite[Theorem~5.16]{FNOP2025} and is trivial. Fix an oriented
trivialization, using the orientations of the page and the ambient
manifold.
For an open subset $O$ of this surface, let $C(O)$ be its open
cylinder. Over $O$ choose nested normal tubes $N_1,N_2$ and a
truncated cylinder $C_1(O)$ so that
\[
 N_1\subset C_1(O)\subset N_2\subset C(O).
\]
For example, take variable tube radii to fit $N_2$ inside $C(O)$.
Compactness of each fiber and properness of $p$ allow a positive
cylinder height on a neighborhood of each base point for which the
cylinder fits inside $N_2$. Choose a positive continuous minorant and
then shrink the normal radii once more. After deleting $O$, the
inclusions of the first space into the third and of the second into
the fourth are homotopy equivalences by radial and cylinder
rescaling. Hence the middle inclusion has both a left and a right
inverse up to homotopy, and all three inclusions are homotopy
equivalences. The deleted cylinder retracts up to homotopy to
$S(O)$, and the deleted tube to its circle bundle $O\times S^1$.
The projection of the latter to $O$ agrees up to homotopy with $p$
on the former. Indeed, contract a normal radius inside the tube
and apply the cylinder projection to this path, including its
endpoint on $O$.

For $O'\subset O$ in the same flat patch, use the same normal chart
and choose the radii and height over $O'$ smaller than the
corresponding restricted functions over $O$. The two chains of
deleted neighborhoods then map into one another by inclusions.
Normalizing a nonzero normal vector to a unit vector commutes with
these inclusions. So does projection to the source in the deleted
cylinder. This gives a homotopy-commutative square
\[
 \begin{array}{ccc}
 S(O')&\longrightarrow&S(O)\\
 \big\downarrow{\scriptstyle\simeq}&&\big\downarrow{\scriptstyle\simeq}\\
 O'\times S^1&\longrightarrow&O\times S^1 ,
 \end{array}
\]
whose lower arrow preserves the oriented normal circle. In a larger
page disk that can contain a nonflat point, its winding is still
one, by applying the nested-disk marking of Lemma~\ref{lem:duality}
to a small regular disk in $O'$. The argument also applies over
a twice-punctured flat disk, whose oriented normal bundle is trivial.

Annular sources are irreducible. A tame sphere in such a source bounds
a ball in the larger disk source by Lemma~\ref{lem:duality},
using a disk exhaustion if the larger disk has no compact closure
in the page. A fiber over an omitted
point is connected and misses the sphere. If it entered the ball, a
whole smaller disk source would lie in that ball by properness,
contradicting the isomorphism on $H_1$ for nested disks. Hence the
ball lies in the annular source. The same reasoning works for a disk with two punctures.

Properness and connectedness of the fibers identify the ends of
each source with those of its base by pulling back compact exhaustions
and their connected complementary end neighborhoods. In any thin
essential open subannulus choose a compact oriented surface separating
its ends in the source. One can take a regular intermediate level of
a PL approximation with bounded error to a proper radial coordinate
valued in $\R$. Orient the level from the negative to the positive
end. Its algebraic intersection with a proper arc joining the two
ends is one, and its intersection with every closed curve is zero.
Since $H_2$ of the band source is $\Z$, the first pairing shows
that the level represents a generator. The second therefore vanishes
on every class in $H_2$ paired with a compact loop.
Compress the level in the band, preserving the sum of its oriented
classes, and discard spheres, which bound balls. Some incompressible
component $T$ has nonzero class. Its group injects into $\Z^2$,
so $T$ is a torus. A nonseparating $T$ would meet a closed curve
algebraically once. A compact side would bound $T$. Thus $T$
separates the two ends. A proper arc crossing it just once pairs
to one with $[T]$, so $[T]$ too is primitive. The marked homotopy
equivalence to $T^2$ consequently has degree $\pm1$ on $T$ and
induces a $\pi_1$-isomorphism there. The inclusion of this essential
band into the full annulus is a homotopy equivalence on the base.
The square above now identifies both source groups with $\pi_1 T$.
It also shows that $[T]$ generates the second homology of the full
annular source. The same intersection argument in that source
shows that $T$ separates its two ends.

In successive disjoint bands choose such tori. Between two lies a
compact irreducible region. A ball bounded by an interior sphere
cannot contain either essential boundary torus. Both boundary
groups inject into the adjacent pieces since they inject into the
annular source. Van Kampen normal form now puts the region group
inside the annular source group, which is already supplied by
either boundary torus. Thus both boundary inclusions are group
isomorphisms. Peripheral recognition for Haken three-manifolds
\cite[Corollary~6.5]{Waldhausen1968} identifies the region with
$T^2\times[0,1]$. Indeed both boundary groups inject, the
isomorphism respects both peripheral subgroups, and the product
contains an essential vertical annulus. The successive product
coordinates can be made to agree on their common tori by extending
a boundary homeomorphism across a product. Tori exhausting both
ends thus give the open product.

For a regular disk, use annuli approaching its unique end. Truncating
the resulting product collar leaves a compact core with one torus
boundary and fundamental group $\Z$. The core is irreducible. Indeed,
a sphere in its interior bounds a ball in the full source, and the
connected noncompact tail misses the sphere and cannot lie in the
ball. The loop theorem gives a compressing disk for the torus. The
compressed sphere bounds a ball, so the core is a solid torus.

For two punctures, truncating the three annular ends leaves a compact
core which is irreducible by the same argument applied to each tail.
The marked tube calculation identifies its group
with $\Z\times F(a,b)$ and its peripheral subgroups, up to conjugacy,
with the products of $\Z$ with
$\langle a\rangle,\langle b\rangle,\langle (ab)^{-1}\rangle$.
The peripheral inclusions are injective. In the product of a circle
and a pair of pants these are precisely the three boundary groups,
and the circle over an essential proper arc is an incompressible
annulus. The same recognition theorem identifies the core with this
product. The three distinct peripheral conjugacy classes identify
the ends, and the marked normal class generates the center. Attaching
the end collars completes the proof.
\end{proof}

\subsection{The knot at a nonflat point}
The following use of Property~R gives control of a compression in
the region where its disk is found. This will be needed for
neighborhoods of the one-skeleton.

\begin{lemma}\label{lem:exterior}
At each nonflat point $x$ in an open two-cell, $F_x$ has arbitrarily small
compact manifold neighborhoods $A$ homeomorphic to the exterior of a
nontrivial knot in $S^3$. The normal circle to the regular punctured disk
gives a slope $m$ on $\partial A$ with $A(m)\cong S^3$. If $\Delta$
compresses $\partial A$ on its exterior in $Y$, then $A$ together with a thin
regular neighborhood of $\Delta$ is a ball.
\end{lemma}
\begin{proof}
By Theorem~\ref{thm:defects} choose a coordinate disk $D$ whose only nonflat
point is $x$. The punctured disk is locally flat. Its inverse image is
$T^2\times\R$ by Lemma~\ref{lem:models}, with the two ends corresponding to
$x$ and the outer end of $D$. A level torus cuts off a compact neighborhood
$A$ of $F_x$. On the outer side is a product collar, so $A\simeq S(D)$.
Levels towards $x$ give cofinal neighborhoods of $F_x$ differing by product
collars. The manifold $A$ is irreducible and has the homology of $S^1$.

The map of this annular source to the punctured disk induces a surjection
$\Z^2\to\Z$ with primitive kernel generated by the normal slope $m$, under
the marking in Lemma~\ref{lem:models}. Delete $x$ from an open truncated
cylinder over $D$. Its positive-height part retracts up to homotopy to $S(D)$
and its cylinder over $D\setminus\{x\}$ to the punctured disk. Their overlap
has the homotopy type of the annular source. The map on fundamental groups
from the overlap to the punctured disk is onto with kernel $\langle
m\rangle$. Van Kampen therefore identifies the group of the punctured
cylinder with
\[
 \pi_1 A/\langle\!\langle m\rangle\!\rangle .
\]
 The original cylinder is a contractible four-manifold, and deleting an interior point leaves its fundamental group trivial. Consequently the Dehn filling $A(m)$ is a simply connected closed three-manifold, hence $S^3$. The core of the filling solid torus is a knot with exterior $A$. If $A$ were a solid torus, its cofinal product-collared copies would give the cyclic-image criterion at $x$. The knot is therefore nontrivial.

Attaching a thickening of an exterior compressing disk yields a compact $A'$
with one spherical boundary component. The closed manifold obtained by
capping that sphere is both a surgery on the knot and a connected-sum factor
of $Y=\#^g(S^1\times S^2)$. Prime decomposition and the Poincar\'e theorem
identify it with $\#^j(S^1\times S^2)$. Its first homology is a quotient of
$\Z$, so $j\le1$. For $j=1$ the surgery slope must be the longitude, and zero
surgery would yield $S^1\times S^2$. Gabai's Property~R excludes this for a
nontrivial knot \cite[Corollary~8.3]{GabaiR}. Hence the capped manifold is
$S^3$, so $A'$ is a ball. This ball lies in any open region containing $A$
and $\Delta$ when the thickening is sufficiently small.
\end{proof}

\section{Straightening over a locally flat disk}
\label{pl:section}

Let $P$ be an open disk consisting of regular points of a page. Suppose it
comes with a continuous map
$\chi:D^2\to L$ restricting to a homeomorphism
$\Int D^2\to P$ and taking $\partial D^2$ into $L\setminus P$.
An original characteristic map, its restriction to a closed triangle
in a subdivision, and a closed coordinate disk provide the three cases
of interest. Write $U=S(P)$. Although $U$ is an open solid torus by
Lemma~\ref{lem:models},
an arbitrary product chart need not respect the projection near the
frontier of $U$ in $Y$. We therefore change $p$ by reparametrizing
the positive levels of its mapping cylinder.

\begin{proposition}\label{prop:straighten}
There is a map $p':Y\to L$ agreeing with $p$ on $Y\setminus U$
and presenting the same adjunction by a homeomorphism relative to $L$.
In suitable coordinates $U\cong S^1\times\Int D^2$,
$p'(s,z)=\chi(z)$. This can be done simultaneously on finitely many
disjoint such disks. If their rims miss all the selected open disks,
one can also extract the entire disks as two-handles, leaving a
mapping-cylinder presentation on the complement of their interiors
in $L$.
\end{proposition}

\subsection{Approximating the projection in plane coordinates}

Put $\rho(x)=x/(1+|x|)$ for $x\in\R^2$. Use $\chi\rho$ to identify
$P$ with $\R^2$, and write $p_P:U\to\R^2$ for $p$ in these
coordinates.

\begin{lemma}\label{pl:approximation}
For each $\epsilon>0$ there is a homeomorphism
$\beta:U\to S^1\times\R^2$ such that
$\|\operatorname{pr}_2\beta-p_P\|_\infty<\epsilon$.
\end{lemma}

\begin{proof}
We construct a circle bundle over a triangular subdivision of the
plane. The circles will first be specified over the vertices, then
over thickened edges and finally over the complementary faces. We
must check that the bands at each vertex occur in the planar cyclic
order.

\emph{Vertices and edges.}
Triangulate the plane by equilateral triangles of side $d$. Use
disjoint disks $D_v$ of radius less than $d/10$ about the vertices.
Let $F_v=p_P^{-1}(v)$. In the product $U\setminus F_v$ take a
cross-sectional torus $T_v$ near the end over $v$. Its compact
side $V_v$ in $U$ is contained in $S(D_v)$ and contains
$S(D'_v)$ in its interior for a smaller disk $D'_v$ about $v$.
Indeed, the product neighborhoods of the end over $v$ and the
punctured disk sources about $v$ are cofinal. Adding back $F_v$
gives the two inclusions. Since $T_v$ was chosen as a cross-section,
its exterior in $U$ is a product collar. Thus $V_v\hookrightarrow U$
is a homotopy equivalence. The compact core argument of
Lemma~\ref{lem:models} shows that $V_v$ is a solid torus.

For each edge $vw$ choose a narrow open disk following the edge,
within distance $d/10$ of it, which stops short of both vertices
and reaches into $D'_v,D'_w$.
The corridors can be chosen pairwise disjoint and disjoint from
all nonincident vertex disks. Puncture each corridor twice, once
in each terminal region. In its marked product from
Lemma~\ref{lem:models}, the circle times an arc between the two
puncture ends supplies a compact annulus. Choose its boundary
components deep enough to lie in the interiors of $V_v,V_w$.
Its core has unit winding in $U$. Use the unique PL structure on
three-manifolds up to isotopy to choose PL tori and annuli, and
put them in general position, keeping annuli in their corridors and
their ends in the indicated interiors.

Remove inessential intersection circles with the vertex tori as
follows. A circle of intersection bounds a disk on the annulus
precisely when it bounds one on $T_v$: the annulus misses $F_v$,
$T_v$ injects in $U\setminus F_v$, and the annulus injects in $U$.
Choose an innermost such disk on $T_v$ among intersections with all
incident annuli. Replace the corresponding annulus disk by a parallel
copy of the torus disk on the side occupied by the retained annulus
near its boundary. The disk interior misses all annuli, so a sufficiently
small push-off misses the remaining annuli and their retained parts.
The new disk can be chosen in $S(D_v)$ away from every vertex fiber
and every other vertex torus. Replacing a disk leaves an essential
loop on the annulus untouched and deletes
intersections without creating any. The operation terminates at each
vertex. Each edge receives only finitely many modifications, at its two
ends, and the construction is locally finite. On the remaining annulus
all intersections are essential. Between consecutive intersections
with different endpoint tori take the intervening subannulus. Its
interior lies outside both vertex solids, since it meets neither
torus and its closure meets both. Thicken these disjoint subannuli to
annular bands, within the corridor and the two endpoint neighborhoods.

\emph{The cyclic order.}
The boundary annuli of the bands give parallel fibrations on each
$T_v$. Extend across their complementary annuli. The resulting
boundary fiber has unit winding in $V_v$ since it has unit winding
in $U$. An oriented circle bundle on the boundary of a solid torus
with this property extends over that solid torus. Indeed, adding an
integral multiple of the fiber to a section makes the section
null-homologous in the solid torus. It remains primitive, hence is the
meridian up to sign. With this choice the boundary trivialization
extends by the meridian criterion. This extends the given boundary
projection pointwise.

Denote the union of the bands and vertex solids by $H$. It is a
three-manifold with boundary, after rounding the band corners, and
a circle bundle over the surface $R$ obtained by thickening the
abstract lattice. Take all thickenings within the edge corridors and
endpoint disks. The generator of
$H_1(U)$ orients every fiber and the orientation of $U$ then orients
$R$. Every simple closed curve in $\Int R$ separates $R$. Otherwise a
second simple closed curve would cross it once. The torus over the
first curve and a section over the second would then have intersection
number $\pm1$ in $U$, contrary to $H_2(U)=0$. Both restricted circle
bundles are trivial since they are oriented.

Apply this to the simple closed curve formed by the three edges
of an elementary triangle. Delete the triangle's three vertices from the
lattice. The remaining
graph is connected. Indeed, the exterior neighbors of the three
vertices form a connected circuit around them in the planar lattice,
so any path through the deleted vertices can be rerouted along this
circuit. There is no chord joining two triangle vertices. Thus every
other incident edge germ leads to the connected remaining graph and
lies on the same side of the separating curve in $R$. On the opposite
side the two triangle edges are consecutive at all three vertices.
Following the boundary of the thickening on this side therefore
traces exactly the three edges of the triangle.

Each lattice edge belongs to two elementary triangles. If both used
the same side of its edge rectangle, following that side to the
next vertex would give two distinct successors for a single boundary
arc. Hence the two triangles use opposite sides. This exhausts
both sides of every rectangle. Every boundary component of $R$ meets
such a side, since the unglued arcs of every vertex disk end on
edge rectangles. Thus each boundary component is the circle of a
single elementary triangle. At each vertex the six incident
triangles specify which pairs of edge germs are consecutive, giving
the planar cyclic order up to reversal.

\emph{Filling the faces.}
For a triangle $f$ let $T_f$ be the torus over its boundary circle
in $R$, and let $D_f$ be the disk of radius $3d$ about its Euclidean
barycenter. The three edge corridors and vertex disks used by $f$
lie in $D_f$, so $T_f\subset S(D_f)$. This open solid torus contains
a fiber of $T_f$ of winding one, by the disk marking. Since
$\pi_1 S(D_f)=\Z$, the loop theorem gives a compression of $T_f$.
Compressing gives a sphere bounding a ball by irreducibility.
Reversing the compression either puts $T_f$ in a ball or exhibits
$T_f$ as the boundary of a ball with one $1$-handle. The first
possibility would kill the fiber in $H_1(S(D_f))$. We obtain a
compact solid torus $A_f\subset S(D_f)$ bounded by $T_f$.

The connected interior of $H$ misses $T_f$ and meets vertex blocks
over arbitrarily distant lattice vertices. It lies outside $A_f$,
since a compact subset of $U$ has compact image under $p_P$. Every
other boundary torus of $H$ also lies outside $A_f$, being disjoint
from $T_f$ and contained in the closure of $\Int H$. Consequently
the fillings are disjoint. Indeed, the interiors of two compact
sides bounded by disjoint separating tori are disjoint or nested,
and nesting would put one boundary torus inside the other filling.
The class of a boundary fiber maps to a generator under
$H_1(A_f)\to H_1(U)$. Both groups are infinite cyclic, so the
fiber already generates $H_1(A_f)$. The meridian argument thus
extends the specified boundary bundle over a disk. For compact $K\subset U$,
$p_P(K)$ meets only finitely many of the disks $D_f$. The same bound
applies to the vertex and edge blocks, so all blocks form a locally
finite family of compact subsets of $U$. Their union is closed.
It is open as well, since every boundary torus of $H$ now has a
collar on both sides. Connectedness gives $U=H\cup\bigcup_f A_f$.

Give the Euclidean lattice the corresponding decomposition into
small vertex disks, thin edge rectangles and closed face disks.
Match the two sides of each edge rectangle by its two named faces.
The cyclic order just proved permits the matching to extend over
each vertex disk, and the boundary homeomorphism of each remaining
face extends over its disk. Local finiteness makes the resulting
identification of the bundle base with $\R^2$ a homeomorphism.
Choose the planar blocks within the same disks $D_f$ as their
counterparts. On any block both $p_P$ and the bundle projection
then take values in one such disk, so their distance is at most $6d$.
Trivializing the circle bundle over $\R^2$ preserves its projection.
Taking $6d<\epsilon$ proves the lemma.
\end{proof}

\subsection{Relative control at the attaching circle}

To join two successive approximations we need to cut off the
coordinate change near the end of the open solid torus. Compactify
$S^1\times\R^2$ radially in the second factor and collapse the
circle over each $z\in\partial D^2$. The map
\[
 (s,z)\longmapsto \bigl(\sqrt{1-|z|^2}\,s,z\bigr)
       \in S^3\subset\mathbb C^2
\]
identifies the quotient of $S^1\times D^2$ with $S^3$. The added
circle is the unknot $J=\{0\}\times S^1$, and projection to $z$
extends to a continuous map $\bar\pi:S^3\to D^2$.

\begin{lemma}\label{pl:cutoff}
An orientation-preserving homeomorphism $a$ of $S^3$ fixing $J$
pointwise can be approximated uniformly by homeomorphisms equal to
the identity near $J$.
\end{lemma}

\begin{proof}
Use a zero-framed tube of $J$. Small ambient uniqueness of the
normal microbundle \cite[Theorem~A]{KirbySiebenmannNormal}, applied
to this tube and its image, gives an arbitrarily small ambient isotopy
fixing $J$ and aligning the normal projection germs. After the isotopy
the homeomorphism has the form $(u,z)\mapsto(u,e_u(z))$ on a smaller
tube, where $e_u:D_r^2\hookrightarrow\Int D_R^2$ are continuous in
$u$, preserve orientation and fix the origin. We may first prescribe
arbitrarily small $R$ and then choose $r$.

By the continuous extension of disk embeddings in
\cite[\S3.8.2]{Yagasaki}, there are orientation-preserving
homeomorphisms $E_u$ of $D_R^2$ extending $e_u$ and depending
continuously on $u$. In the punctured disk the loop $u\mapsto E_u(R)$
is homotopic to $u\mapsto e_u(r/2)$ by moving along the positive
radius. The latter loop has winding zero. Its winding is the linking
number with $J$ of the image of a zero-framed pushoff, and the
ambient homeomorphism preserves this linking number.

Consequently the boundary maps admit lifts
$E_u(Re^{i\theta})=Re^{if_u(\theta)}$ continuous on $J\times\R$,
with $f_u(\theta+2\pi)=f_u(\theta)+2\pi$. For $R\le s\le2R$
extend $E_u$ by
\[
 s e^{i\theta}\longmapsto s\exp\!\left(i\bigl((2-s/R)f_u(\theta)
                                          +(s/R-1)\theta\bigr)\right).
\]
The interpolated angle is strictly increasing and agrees with
$\theta$ on the outer circle. Extend this fiberwise homeomorphism
by the identity outside the tube. Postcomposing the adjusted map
with the inverse of this extension gives the identity on
$J\times D_r^2$. The correction
moves points only within individual normal disks of radius $2R$,
which can be taken arbitrarily small.
\end{proof}

\subsection{Changing the projection and extracting the handle}

\begin{proof}[Proof of Proposition~\ref{prop:straighten}]
Choose $\beta_0$ from Lemma~\ref{pl:approximation} with error less
than one and $\beta_j$, $j\ge1$, with errors less than one tending
to zero. Reverse the circle coordinate when necessary to arrange
consistent orientations. Write
$\widehat\beta_j=(\id_{S^1}\times\rho)\beta_j$ for the same
coordinates with the second factor in $\Int D^2$. In the original
plane coordinates $\beta_j\beta_0^{-1}$ and its inverse have
horizontal displacement at most two. They preserve limiting radial
directions. Hence $a_j=\widehat\beta_j\widehat\beta_0^{-1}$
extends to an orientation-preserving homeomorphism of $S^3$
fixing $J$ pointwise.

Let $\pi$ denote the second projection on $S^1\times\Int D^2$
and put $q=\rho p_P\widehat\beta_0^{-1}$. Uniform continuity of
$\rho$ gives $\|\pi a_j-q\|_\infty\to0$. By Lemma~\ref{pl:cutoff}
and uniform continuity of $\bar\pi$, choose compactly supported
homeomorphisms $b_j$ of $S^1\times\Int D^2$ such that
$\epsilon_j=\|\pi b_j-q\|_\infty\to0$.

The horizontal displacement of $h_j=b_{j+1}b_j^{-1}$ is at most
$\delta_j=\epsilon_j+\epsilon_{j+1}$. Conjugating by radial scaling
on the radius-$s$ solid torus and extending by the identity changes
the bound to $s\delta_j$. Shrink from $s=1$ to $s=s_j\downarrow0$.
At this last radius the residual homeomorphism is isotopic to the
identity relative to the boundary of the solid torus. For this last
assertion, restore a meridional disk by uniqueness up to isotopy
relative to its boundary, fix it pointwise by an Alexander isotopy
and isotopy extension, then cut along it and use the ball Alexander
isotopy. The track changes the horizontal coordinate by at most
$2s_j$. Reversing these two tracks gives $k_{j,t}$ from the identity
to $h_j$ with displacement at most $\max(\delta_j,2s_j)$.
Choose $0<t_1<t_2<\cdots$ tending to $1$.
On $[0,t_1]$ let $B_t$ be an isotopy from the identity to $b_1$,
stationary near zero, supported in a closed solid torus of radius
less than one. For $t\in[t_j,t_{j+1}]$ set
$B_t=k_{j,\tau}\circ b_j$, where $\tau=(t-t_j)/(t_{j+1}-t_j)$
parametrizes the track from the identity to $h_j$. This joins
$b_j$ to $b_{j+1}$, and throughout the interval we have
\[
 \|\pi B_t-q\|_\infty
 \le \|\pi B_t-\pi b_j\|_\infty+\|\pi b_j-q\|_\infty
 \le \max(\delta_j,2s_j)+\epsilon_j .
\]
The right side tends to zero. Each compact subinterval of $[0,1)$
meets only finitely many tracks, all supported away from the added
circle $J$.

On $U$ put $\lambda_t=\widehat\beta_0^{-1}B_t^{-1}\widehat\beta_0$, and extend
by the identity elsewhere on $Y$. From
$\|qB_t^{-1}-\pi\|_\infty=\|q-\pi B_t\|_\infty$ and uniform
continuity of $\chi$ it follows that $p\lambda_t\to p'$ uniformly
on $Y$. The limit is $\chi\pi\widehat\beta_0$ on $U$ in the compact
horizontal coordinates, and equals $p$ elsewhere. In particular
$p'$ is continuous across the frontier of $U$, as a uniform limit
of continuous maps. Parametrize the collar by $t$ increasing to
$1$ at $L$. Send the point $[y,t]$ of the new adjunction, for
$t<1$, to $[\lambda_t(y),t]$ in the old one. Fix a compatible metric
$d$ on the old adjunction. Compactness of $Y$ and continuity of
its quotient map give $\omega(t)=\sup_y d([y,t],p(y))\to0$.
Since $p'(y)$ lies in the common copy of $L$, we obtain
\[
 \sup_y d([\lambda_t(y),t],p'(y))
 \le \omega(t)+\sup_y d(p\lambda_t(y),p'(y))\longrightarrow0 .
\]
The map extends continuously by the identity on $L$, also across
the frontiers of the selected patches. It extends over the exterior
by the initial stationary interval. The resulting continuous
bijection of compact Hausdorff adjunctions is a homeomorphism.
For finitely many disjoint patches the supports at each $t<1$ can
be combined, and the same uniform estimate applies.

\emph{Extraction of a whole disk.}
Fix $0<r_0<1$ in its new product
coordinates. In the horizontal factor approximate
$k(r)=\min(r/r_0,1)$ by radial homeomorphisms fixed near $r=1$.
Explicitly, for $0\le t<1$ send $0,r_0,(1+R_t)/2,1$ piecewise
linearly to $0,R_t,(1+R_t)/2,1$, where $R_t=r_0+(1-r_0)t$.
These start at the identity and converge uniformly to $k$. The
preceding collar argument gives another presentation relative to
$L$. The closed solid torus maps by $(s,z)\mapsto\chi(z/r_0)$
for $|z|\le r_0$, and its remaining annulus maps by
$(s,ru)\mapsto\chi(u)$, $r_0\le r<1$.

Collapse the circle over each point of $D_{r_0}^2$, including
the rim, before making any further identifications in $L$. In the collar this
has the effect of attaching
a two-handle. Indeed the local orbit space is the three-ball
$Q=D_R^2\times[0,a]$, $r_0<R<1$, with circle collapsed over
$D_{r_0}^2\times\{0\}$. For an attached handle the orbit space is
$Q\cup(D_{r_0}^2\times[-1,0])$ with circle collapsed over its new
bottom. Send the marked disk to that bottom by the identity in
$z$, fix the top and outer sides, and extend across the remaining
boundary annulus preserving the angular coordinate. Extend over the
balls, and lift using the identity on the circle coordinate. Thus each
new rim point indexed by $u$ retains its original attaching value
$\chi(u)$, including when several rim parameters have the same image.

Let $W$ be the result of attaching these handles to $H_g$, and put
$L_0=L\setminus\bigcup P$. The map from $\Int W$ is bijective
onto $M\setminus L_0$, since its new interior points are precisely
the interior points of the selected disks. Its boundary maps into $L_0$.
The induced compact Hausdorff adjunction is $M=L_0\cup_{q_0}W$
relative to $L_0$. A collar of $\partial W$ supplies its mapping
cylinder. For a strictly smaller closed disk $D$ in a straightened
patch, the whole cylinder above $D$ is instead the direct product
$D\times\operatorname{cone}(S^1)$, attached on $D\times S^1$.
The boundary solid torus contributed on the other side is
$\partial D\times\operatorname{cone}(S^1)$, with meridian the
original normal circle.
\end{proof}

\section{Loops in the complement of the one-skeleton}
\label{gr:section}

Let $p:Y=\partial H_g\to L$ be the projection from
Theorem~\ref{thm:cylinder}, let $G=L^{(1)}$, and write
$S(O)=p^{-1}(O)$. Denote by $\mathcal B$ the set of nonflat points in
the open two-cells of $L$. By Theorem~\ref{thm:defects}, its
intersection with each open two-cell is closed and discrete there.
It can accumulate on the compact graph $G$. Write
\[
                       R=G\cap\overline{\mathcal B},
\]
taking the closure in $L$. We will show that $G$ can be avoided
by a disk filling a loop in its complement. The local issue is
concentrated on $R$. Multiple traversals of an edge give
nontrivial normal homology classes, which prevent accumulation.
At a single traversal the corresponding source is acyclic, and the
compression argument of Section~\ref{sec:defects} applies again.

\subsection{Incidence along an edge}

Let $\alpha$ denote the union of the attaching maps from the
characteristic circles of the two-cells to $G$. Subdivide $G$ at one
image value from each circle. For an open interval $J$ with closure in
the interior of an edge of this subdivision, each component $I$ of
$\alpha^{-1}(J)$ is an open interval, and $\alpha|_I:I\to J$ is
proper. Give the edge and the characteristic circles orientations.
Write $d_I$ for the proper degree of this restriction. The limits at
the two ends belong to $\partial J$. The degree is $1$ or $-1$ when
these limits differ and zero when they agree. Only finitely many
components can traverse $J$ from end to end, since the compact inverse
image of its midpoint is covered by the components of $\alpha^{-1}(J)$.

In each characteristic disk take an inward collar of the attaching
circle, with coordinate $s$ vanishing on the rim. The union of $J$
with the strips $I\times[0,\delta)$, attached by $\alpha$, is an open
subset $O=O(J,\delta)$ of $L$ for $0<\delta<1$. It retracts onto $J$.
The complement $O\setminus J$ is the disjoint union of the open strips.
Use compactly supported \v Cech cohomology. Write $u_J$ and $u_I$
for the generators of $H_c^1(J)$ and $H_c^1(I)$ given by the
chosen orientations. The closed-subset exact sequence for $J\subset O$
gives
\begin{equation}
\label{gr:incidence}
 H_c^1(J;\Z)\xrightarrow{\ \partial_O\ }\bigoplus_I\Z e_I
       \longrightarrow H_c^2(O;\Z)\longrightarrow0,
 \qquad \partial_O u_J=\sum_I d_I e_I .
\end{equation}
Indeed, $H_c^2(J)=0$, and $H_c^2(O\setminus J)$ is the direct
sum over the open strips, since a compact subset of their disjoint
union meets only finitely many strips.

To compute the $I$-coordinate, put $T_I=I\times[0,\delta)$ and
$T_I^\circ=I\times(0,\delta)$. The characteristic map induces
a proper map of pairs $(T_I,I\times\{0\})\to(O,J)$. To check
properness, restrict the map from the finite union of closed
characteristic disks to the inverse image of $O$. This restriction
is proper, and $T_I$ is a closed and open component of its domain.
On the closed subsets the map is $\alpha_I=\alpha|_I$. On the open
complements it identifies $T_I^\circ$ with one closed and open strip.
Naturality of the connecting homomorphism therefore gives the square
\[
 \begin{array}{ccc}
 H_c^1(J)&\xrightarrow{\ \partial_O\ }&H_c^2(O\setminus J)\\
 {\scriptstyle\alpha_I^*}\big\downarrow&&
                  \big\downarrow{\scriptstyle\operatorname{pr}_I}\\
 H_c^1(I)&\xrightarrow{\ \partial_I\ }&H_c^2(T_I^\circ).
 \end{array}
\]
The one-point compactification of $T_I$ is a closed disk, so
$H_c^*(T_I)=0$ and $\partial_I$ is an isomorphism. Set
$e_I=\partial_Iu_I$, which fixes the suspension sign in the inward
coordinate. By proper degree, $\alpha_I^*u_J=d_Iu_I$. The square
now gives $\operatorname{pr}_I\partial_Ou_J=d_Ie_I$, including for
a strip whose two ends map to the same end of $J$. Finiteness of
the nonzero degrees was checked above.

Since $O$ is contractible, \eqref{eq:source-duality} identifies
\begin{equation}\label{gr:strip-meridians}
 H_1(S(O))\cong H_c^2(O)
 \cong \left(\bigoplus_I\Z e_I\right)
                  \bigg/\left\langle\sum_I d_I e_I\right\rangle .
\end{equation}
To identify the class of $e_I$, choose a small regular disk in its
strip and orient it so that extension by zero sends its orientation
class to $e_I$. By the naturality in Lemma~\ref{lem:duality}, the
normal circle to this disk represents the image of $e_I$ in
$H_1(S(O))$. This holds also for a strip of degree zero.

\begin{lemma}
\label{gr:two-strips}
If two components of $\alpha^{-1}(J)$ traverse $J$, then $R\cap J$
is empty.
\end{lemma}

\begin{proof}
The relation in \eqref{gr:incidence} has at least two nonzero
coordinates. Hence every individual $e_I$ is nonzero in $H_1(S(O);\Z)$,
including those with $d_I=0$. Fix $y\in J$ and a smaller neighborhood
$O'$ of $y$ with compact closure in $O$. The source $S(O)$ is connected
by properness and connectedness of the fibers. A compact connected
three-dimensional submanifold $C\subset S(O)$ contains
$p^{-1}(\overline{O'})$ in its interior.

For any finite collection of nonflat points in $O'$ choose pairwise disjoint
compact knot exteriors $A_i\subset\Int C$ in their individual strips,
using Lemma~\ref{lem:exterior}. Their preferred peripheral normal
circles are nonzero in $H_1(S(O);\Z)$ by \eqref{gr:strip-meridians}.
A compression of $\partial A_i$ in $C$ must be exterior, since the
boundary of a nontrivial knot exterior is incompressible in that
exterior. Lemma~\ref{lem:exterior} then places $A_i$ in a ball in $C$,
contradicting the nonzero normal circle. Thus these tori are
incompressible in $C$. No two are parallel. A product between them
would have to lie outside both disjoint exteriors. Its union with
the two exteriors would be a nonempty compact boundaryless
three-manifold embedded in the connected open three-manifold $S(O)$,
contrary to invariance of domain. The bounded-Betti-number finiteness
theorem of Freedman and Freedman bounds the size of such a family in
the fixed $C$ \cite{FreedmanFreedman}. Indeed, all the surfaces
are tori with first Betti number two, and none is a disk or an annulus. There
are therefore only finitely many nonflat points in $O'$.
\end{proof}

\subsection{Local fundamental groups off the graph}

Recall that $G$ is pointwise $1$-LCC at $y$ if for every neighborhood
$U$ of $y$ there is a neighborhood $U'\subset U$ of $y$ such that
every loop in $U'\setminus G$ contracts in $U\setminus G$.

\begin{proposition}
\label{gr:lcc}
The graph $G\subset M$ is pointwise $1$-LCC off a countable subset.
\end{proposition}

\begin{proof}
\emph{Points away from accumulation.}
First take $y\in G\setminus R$. Choose a neighborhood $O\subset L$ of
$y$ disjoint from $\mathcal B$. In each characteristic disk select all
closed triangles of a sufficiently fine triangulation that meet the
inverse image of $y$. This inverse image lies on the rim and is
compact, so all selected triangles map into $O$. Subdivide $G$ at the
images of the boundary vertices. The interior triangles and the edges
off the old rims give a finite CW refinement, with the restriction of
the original attaching map on every rim arc. The unselected closed
triangles miss a common neighborhood of $y$. Extract all selected
open triangles by the whole-face construction of
Proposition~\ref{prop:straighten}. The remaining target near $y$ is a
finite graph containing the original graph as a subgraph. An isolated vertex
of this local graph is tame in a coordinate ball. Otherwise the collar
of the new boundary exhibits a mapping cylinder over each open edge
interval. Truncate a small star centered at $y$ inside a four-chart,
including its endpoints among its vertices. Every nonvertex of this
finite star has a mapping-cylinder neighborhood in the chart, with
proper projection from an open three-manifold. The theorem of Bryant
and Lacher gives tameness of this star in the chart
\cite[Theorem~4.1]{BryantLacher}. Its original subgraph is locally
tame at $y$, and hence is $1$-LCC there by general position in the
four-chart.

\emph{Reduction to one strip.}
Now consider $y\in R$. Discard the graph vertices and all local
extreme values of the attaching maps in open-edge coordinates. The
latter set is countable, since every local extremum value is a maximum
or minimum on some closed rational parameter interval contained in
the inverse image of that coordinate edge. Each remaining $y$ has
at least one preimage on the characteristic circles, by compactness
of the finitely many characteristic disks. Every neighborhood of each
such preimage takes values on both sides of $y$. If two preimages
existed, two disjoint parameter intervals would each contain a
traverse of every sufficiently small interval about $y$. Indeed,
between a visit to each of its two endpoints one can choose the last
visit to the first before the first visit to the second. The resulting
two traversing components contradict Lemma~\ref{gr:two-strips}.
Hence $y$ has a unique crossing preimage.

On each open edge let $A$ be the set of points of $R$ remaining
after the preceding exclusions, and choose a countable dense subset
$D_A\subset A$. The points of $A$ isolated from the left are
countable. In edge coordinates each such $y$ is the least point of
$A$ greater than some rational number $r<y$. The same holds on the
right. After discarding these two countable sets, every remaining
$y$ can be bracketed arbitrarily closely by points $a<y<b$ of $D_A$.

For $J=(a,b)$, each of $a,b$ has
exactly one preimage. On each side of the unique preimage of $a$, continuity
and the intermediate value theorem force the sign of $\alpha-a$ to be
constant sufficiently near that preimage. The two signs are opposite since
$a$ is a crossing value. Thus exactly one parameter germ there enters $J$,
and the same holds at $b$. Every interval component of $\alpha^{-1}(J)$
consumes
two entering germs, and no whole circle lies above $J$. Consequently
there is exactly one component, running from $a$ to $b$. Rational
collar heights and these countably many endpoint pairs give a
countable collection of neighborhoods $O(J,\delta)$ cofinal at every
remaining $y$. For cofinality, compactness of the characteristic
circles puts all preimages of sufficiently short closed intervals
about $y$ in any prescribed neighborhood of its unique preimage.
One may then shrink the collar height.

\emph{The inverse image of a one-strip neighborhood.}
Each such $O$ has one strip of degree $\pm1$. Its compactly supported
cohomology vanishes by \eqref{gr:incidence} and the same closed-open
sequence in the other degrees. Since $O$ retracts onto $J$,
\eqref{eq:source-duality} gives $\widetilde H_*(S(O))=0$. The complementary arc in the characteristic
circle maps to a path from $a$ to $b$ in $G\setminus J$. Consequently $G\setminus J$ is
connected. The remaining part of its characteristic disk also meets
this graph and is connected. All other disks attach there, so
$L\setminus O$ and its inverse image in $Y$ are connected. A locally
flat sphere in $S(O)$ is null-homologous and separates $Y$. The
closure of the side missing the connected complementary inverse image
lies in $S(O)$. Its first homology injects into $H_1(Y)$ by the
sphere splitting and factors through $H_1(S(O))=0$. Capping gives
a connected-sum factor of $\#^g(S^1\times S^2)$ with zero first
homology, hence $S^3$ by three-manifold prime decomposition. The
side is a ball. Thus $S(O)$ is irreducible.

\emph{Triviality of the local images.}
Fix one outer neighborhood $O_0$ from the countable family. Consider
only the remaining $y\in R\cap O_0$ for which the family is cofinal.
Mark $y$ if $\pi_1 S(O)\to\pi_1 S(O_0)$ has nontrivial image for
every member $y\in O\subset O_0$. Fix an open set $D\Subset O_0$.
By the construction following Lemma~\ref{lem:packing}, there is a
compact connected irreducible submanifold $Q\subset S(O_0)$ with
$p^{-1}(\overline D)\subset\Int Q$. For finitely many distinct
marked points in $D$, choose pairwise disjoint small source
neighborhoods above disjoint target neighborhoods, then connected
compact submanifolds $K_i\subset\Int Q$ in these source neighborhoods
containing the corresponding fibers in their interiors. Properness
and cofinality put a whole smaller stage $S(O_i)$ inside each $K_i$.

Since $S(O_i)$ is acyclic, its fundamental group is perfect.
Any homomorphism from this group to a group in $\mathcal S$ is
trivial by the subgroup observation in Section~\ref{sec:defects}.
Thus the inclusion $\pi_1 K_i\to\pi_1 S(O_0)$ cannot factor through
a group in $\mathcal S$, since its restriction to $\pi_1 S(O_i)$
has nontrivial image. Lemma~\ref{lem:packing} bounds the number
of these $K_i$ in $Q$, so only finitely many points in $D$ are
marked. Exhausting $O_0$ by relatively compact open sets and then
taking the union over the countable collection of $O_0$ leaves
at most countably many marked points. At every other remaining $y$, each prescribed outer
stage contains a smaller stage whose fundamental group maps trivially
into that of the outer stage.

Take truncated cylinders over these stages, with heights tending to
zero. After removing $G$, such a cylinder is covered by its
positive-height part and the cylinder on $O\setminus G$. The first
retracts to $S(O)$ and the second to the single contractible open
strip. Their intersection is connected by properness and
connectedness of the point inverses. Van Kampen gives a surjection
from $\pi_1 S(O)$ to the complement group, compatible with shrinking
the stage and its height up to basepoint paths. Triviality of the
smaller source image in every prescribed outer source gives the
required $1$-LCC condition.
\end{proof}

\subsection{Avoiding the exceptional points}
We first arrange that a filling disk misses the countable exceptional
set. Local control then suffices to move the disk off the entire graph.

\begin{lemma}
\label{gr:avoid}
If a compact graph $G$ in the interior of a connected topological
four-manifold $V$ is pointwise $1$-LCC off a countable set, then
$V\setminus G\hookrightarrow V$ induces an isomorphism on
fundamental groups.
\end{lemma}

\begin{proof}
Removing a relatively closed subset of covering dimension at most
one from a four-ball leaves it path connected by Alexander duality
and local path connectedness of the open complement. Covering a
path by a chain of chart balls gives the same path-connectedness
assertion in any connected open subset. Near $\partial V$ the graph
is absent. Subdividing a loop into chart balls and replacing its
vertices and edges inside these balls gives a homotopic loop off
$G$, keeping a basepoint outside $G$ fixed. This proves surjectivity.

Suppose a loop in $V\setminus G$ extends to a disk in $V$. With a
complete compatible metric on $V$, the space of disk maps with this
fixed boundary is complete in the uniform metric. Maps missing one
specified interior point $e\in G$ form a dense open subset. For
density take a small chart ball about $e$ disjoint from the boundary
image. A sufficiently fine finite subdivision gives a closed union
of triangles containing the inverse image of a smaller closed ball
in its relative interior and mapping into the chart. Keep the
frontier fixed and move the interior vertices and edges off $e$.
The triangular loops can be filled in the punctured chart, which
is simply connected. Taking the chart arbitrarily small proves
density. Baire's theorem supplies a filling that misses all countably
many exceptional points.

Cover its compact image by open sets in which loops off the graph
contract in $V\setminus G$, using $1$-LCC at the graph points and
small charts elsewhere. Subdivide the disk so that the image of each
closed triangle lies in an assigned member of this cover. Move each
interior vertex off $G$ in a small ball in the intersection of its
incident members. The old edge image lies in a single component of
the intersection of its incident members, and the new endpoints lie
in that same component. Join the endpoints there off $G$ by the
path-connectedness assertion. Retain boundary edges. Each resulting
triangle boundary contracts in $V\setminus G$ by the choice of its
assigned member. The fillings glue along the chosen edges.
\end{proof}

\section{The boundary inclusion}\label{sec:boundary}

We complete the proof of Proposition~\ref{prop:decomp}. We use
a small closed disk in each page so that the rest of that page
is an annulus before the identifications along its outer rim.

\subsection{The two pieces}
Choose one regular open
coordinate disk in each original two-cell and apply
Proposition~\ref{prop:straighten} simultaneously on these disks.
In each product patch take a smaller closed disk $D_i$. Use the
resulting projection $p'$ and put
\[
 B_i=(p')^{-1}(D_i),\qquad T_i=\partial B_i,\qquad
 E_0=Y\setminus\bigcup_i\Int B_i,\qquad
 L'=L\setminus\bigcup_i\Int D_i .
\]
The product cylinder over $D_i$ is a two-handle attached to $H_g$
along the solid torus $B_i$. We check that all of these attachments can be made PL with
their prescribed parametrizations. Take the standard PL structure
on $H_g$. On the union $N\subset Y$ of disjoint open product
neighborhoods of the $B_i$, use also the PL structure from
the coordinates $S^1\times\Int D^2$, choosing the $D_i$ to be PL
disks in these coordinates. By Hamilton's uniqueness theorem
\cite[Theorem~2(2)]{Hamilton}, the identity on $N$ is isotopic
to a PL homeomorphism from the product structure to the structure
induced from $Y$. For a metric on $Y$ we can take the displacement
at $y\in N$ to be less than $d(y,Y\setminus N)$. The isotopy
therefore extends by the identity to $Y$ and then over a collar in
$H_g$. Its endpoint carries the attaching maps to PL embeddings
with the same framings. Thus the resulting $W$ is homeomorphic to
a compact PL handlebody and admits a smoothing
\cite[Theorem~3.5(2)]{FNOP2025}.

Use the part of the collar of $Y$ over $E_0$ for the remaining
piece $V$. In the product charts at $\partial D_i$ the two pieces meet
along the sides of the handles. Rounding the corners gives a
bicollared decomposition $M=W\cup_Z V$ with
\begin{equation}
\label{gr:decomposition}
 V=C\bigl(p'|_{E_0}:E_0\longrightarrow L'\bigr),\qquad
 Z=\partial V=E_0\mathop{\cup}_{\coprod_i T_i}
                \coprod_i (\partial D_i\times D^2_{\rm normal}) .
\end{equation}
The core of each added solid torus on $Z$ is the actual circle
$\partial D_i$. Let $m_i$ be its normal meridian on $T_i$. In the original
attaching solid torus $B_i=S^1\times D_i$ this is the slope of
$S^1\times\{z\}$, $z\in\partial D_i$.

The space $V$ retracts to $L'$. The complement $E_0$ is connected, since
deleting disjoint solid-torus neighborhoods of a finite link leaves a
connected three-manifold. Each characteristic disk has lost exactly one
open interior disk. Retraction of the resulting closed annulus onto
its outer rim fixes that rim and hence descends through the original
attaching map. Together with the cylinder retraction this gives a deformation
retraction of $V$ onto $G$. If there are no two-cells, the collections of
handles and slopes are empty and the same description applies.

\subsection{The two quotient maps}
We compare the map on fundamental groups induced by filling the
boundary tori of $E_0$ with the one induced by adjoining the remaining
parts of the pages. Retaining the maps from $\pi_1 E_0$ identifies the
homomorphism induced by inclusion.

\begin{proposition}
\label{gr:marked}
Both inclusions $Z\to V\setminus G\to V$ induce isomorphisms on
fundamental groups.
\end{proposition}

\begin{proof}
The handles miss a neighborhood of $G$, so the local complement
condition of Proposition~\ref{gr:lcc} holds in $\Int V$ away from
the same countable set. Lemma~\ref{gr:avoid} gives the second
isomorphism. Put $U=V\setminus G$. The residual nonflat points form a closed
discrete subset of $\Int U$, by Theorem~\ref{thm:defects} and the
regular product collar near each $\partial D_i$. Deleting these
points induces an isomorphism on fundamental groups, since a compact
loop or disk encounters only finitely many of them and each can be
avoided in a punctured four-chart. Denote the punctured manifold by
$U^*$.

Inside $U^*$ the remaining part of $L'$ is a properly embedded locally
flat surface $\Sigma$ with neat boundary $\coprod_i\partial D_i$.
Each component $\Sigma_i$ is a half-open annulus punctured at a closed
discrete subset of its interior, and remains connected. Its normal
disk bundle can be chosen to agree with the prescribed product near
the boundary by the relative normal-bundle theorem
\cite[Theorem~5.16]{FNOP2025}. Use disjoint open normal disk-bundle
neighborhoods $N_i$ with radii varying along the sheets. The complement
of the sheets in $U^*$ is exactly $E_0\times(0,1]$ in the cylinder
coordinates, since positive-height points over all the deleted target
points are still present.

For each $i$, the punctured bundle $N_i\setminus\Sigma_i$ is
connected. By the circle-bundle exact sequence its group maps onto
$\pi_1N_i$ with kernel normally generated by a fiber. Transport along
a path on $\Sigma_i$ to its boundary identifies that fiber, up to
conjugacy and inversion, with $m_i$ in the positive-height product.
Applying van Kampen, and using $\pi_1 U^*\cong\pi_1 U$, gives
the homomorphism induced by $E_0\hookrightarrow U$ as
\[
 \pi_1E_0\longrightarrow
            \pi_1E_0/\langle\!\langle m_i\mid i\rangle\!\rangle .
\]
Dehn filling in \eqref{gr:decomposition} gives the same quotient
homomorphism for $E_0\to Z$. Since $E_0\subset Z\subset U$, the
inclusion $Z\to U$ induces the first isomorphism.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:decomp}]
The construction of $W$ and the retraction of $V$ onto $G$ give
(i) and (ii). The composite of the two inclusions in
Proposition~\ref{gr:marked} is $i:Z\hookrightarrow V$, which proves
(iii).
\end{proof}


\begin{thebibliography}{99}

\bibitem{AkbulutKirby}
S. Akbulut and R. Kirby,
\href{https://doi.org/10.1007/BF01420118}{\emph{Branched covers of surfaces in 4-manifolds}},
Math. Ann. \textbf{252} (1980), 111--131.

\bibitem{K3}
R.~\.{I}. Baykur, R.~C. Kirby, and D. Ruberman (eds.),
\href{https://doi.org/10.1090/surv/295}{\emph{K3: A new problem list in low-dimensional topology}},
Math. Surveys Monogr., vol.~295, Amer. Math. Soc., Providence, RI, 2026.

\bibitem{BryantLacher}
J.~L. Bryant and R.~C. Lacher,
\href{https://doi.org/10.1090/S0002-9947-1972-0293641-3}{\emph{Mapping cylinder neighborhoods of one-complexes in four-space}},
Trans. Amer. Math. Soc. \textbf{164} (1972), 333--339.

\bibitem{FreedmanFreedman}
B. Freedman and M.~H. Freedman,
\href{https://doi.org/10.1016/S0040-9383(97)00007-4}{\emph{Kneser--Haken finiteness for bounded 3-manifolds, locally free groups, and cyclic covers}},
Topology \textbf{37} (1998), no.~1, 133--147.

\bibitem{Freedman1982}
M.~H. Freedman,
\href{https://doi.org/10.4310/jdg/1214437136}{\emph{The topology of four-dimensional manifolds}},
J. Differential Geom. \textbf{17} (1982), no.~3, 357--453.

\bibitem{FNOP2025}
S. Friedl, M. Nagel, P. Orson, and M. Powell,
\href{https://nyjm.albany.edu/m/2025/6v.pdf}{\emph{The foundations of four-manifold theory in the topological category}},
NYJM Monogr. \textbf{6} (2025), 1--152.

\bibitem{GabaiR}
D. Gabai,
\href{https://doi.org/10.4310/jdg/1214441488}{\emph{Foliations and the topology of 3-manifolds. III}},
J. Differential Geom. \textbf{26} (1987), no.~3, 479--536.

\bibitem{Hamilton}
A.~J.~S. Hamilton,
\href{https://webhomes.maths.ed.ac.uk/~v1ranick/papers/hamiltontri.pdf}{\emph{The triangulation of $3$-manifolds}},
Quart. J. Math. Oxford Ser. (2) \textbf{27} (1976), 63--70.

\bibitem{Hatcher}
A. Hatcher,
\href{https://pi.math.cornell.edu/~hatcher/AT/AT.pdf}{\emph{Algebraic topology}},
Cambridge Univ. Press, Cambridge, 2002.

\bibitem{Jaco}
W. Jaco,
\href{https://doi.org/10.1090/cbms/043}{\emph{Lectures on three-manifold topology}},
CBMS Regional Conf. Ser. in Math., vol.~43, Amer. Math. Soc., Providence, RI, 1980.

\bibitem{KirbySiebenmannNormal}
R.~C. Kirby and L.~C. Siebenmann,
\href{https://doi.org/10.1007/BFb0066125}{\emph{Normal bundles for codimension 2 locally flat imbeddings}},
in \emph{Geometric topology} (Park City, Utah, 1974), Lecture Notes in Math., vol.~438,
Springer, Berlin, 1975, 310--324.

\bibitem{LacherII}
R.~C. Lacher,
\href{https://msp.org/pjm/1970/35-3/pjm-v35-n3-p14-p.pdf}{\emph{Cell-like mappings, II}},
Pacific J. Math. \textbf{35} (1970), no.~3, 649--660.

\bibitem{LacherSurvey}
R.~C. Lacher,
\href{https://doi.org/10.1090/S0002-9904-1977-14321-8}{\emph{Cell-like mappings and their generalizations}},
Bull. Amer. Math. Soc. \textbf{83} (1977), no.~4, 495--552.

\bibitem{Manolescu}
C. Manolescu,
\href{https://web.stanford.edu/~cm5/Gokova.pdf}{\emph{Lectures on the triangulation conjecture}},
author's revised lecture notes.

\bibitem{Shalen}
P.~B. Shalen,
\href{https://doi.org/10.1090/S0002-9947-2012-05657-1}{\emph{Small optimal Margulis numbers force upper volume bounds}},
Trans. Amer. Math. Soc. \textbf{365} (2013), no.~2, 973--999.

\bibitem{Siebenmann}
L.~C. Siebenmann,
\href{https://doi.org/10.1016/0040-9383(72)90014-6}{\emph{Approximating cellular maps by homeomorphisms}},
Topology \textbf{11} (1972), no.~3, 271--294.

\bibitem{Venema1997}
G.~A. Venema,
\href{https://doi.org/10.1090/amsip/002.1/21}{\emph{Local homotopy properties of topological embeddings in codimension two}},
in \emph{Geometric topology} (Athens, GA, 1993), AMS/IP Stud. Adv. Math., vol.~2.1,
Amer. Math. Soc., Providence, RI, 1997, 388--405.

\bibitem{Waldhausen1968}
F. Waldhausen,
\href{https://doi.org/10.2307/1970594}{\emph{On irreducible 3-manifolds which are sufficiently large}},
Ann. of Math. (2) \textbf{87} (1968), no.~1, 56--88.

\bibitem{Yagasaki}
T. Yagasaki,
\href{https://www.kurims.kyoto-u.ac.jp/~kyodo/kokyuroku/contents/pdf/1419-9.pdf}{\emph{Homotopy types of the components of spaces of embeddings of compact polyhedra into 2-manifolds}},
S\={u}rikaisekikenky\={u}sho K\={o}ky\={u}roku \textbf{1419} (2005), 71--81.

\end{thebibliography}
\end{document}